\documentclass[11pt,letterpaper]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage[skip=0.75\baselineskip,indent=0pt]{parskip}
\usepackage{xcolor}
\definecolor{linkblue}{RGB}{0,56,164}
\usepackage[colorlinks=true,linkcolor=linkblue,citecolor=linkblue,urlcolor=linkblue,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Bounds for Littlewood's Cosine Zero Problem},pdfauthor={Samuel Korsky}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\Z}{\mathbb Z}
\newcommand{\T}{\mathbb T}
\newcommand{\F}{\mathbb F}
\DeclareMathOperator{\supp}{supp}
\title{Bounds for Littlewood's Cosine Zero Problem}
\author{Samuel Korsky}
\date{December 9, 2026}

\begin{document}
{\setlength{\parskip}{0pt}\maketitle}

\smallskip

\begin{abstract}
\noindent Let $A$ be a set of $N$ distinct integers. We prove that $\sum_{a\in A}\cos(ax)$ changes sign at least $c(\log N/\log\log N)^{1/3}$ times in one period for all sufficiently large $N$. For every $N$ we also construct a sum with $N$ distinct positive frequencies and at most $CN^{2/3}$ distinct zeros.
\end{abstract}

\section{Introduction}
\label{sec:intro}

For a finite set $A$ of integers, put $f_A(x)=\sum_{a\in A}\cos(ax)$. For a nonzero real trigonometric polynomial $g$, let $Z(g)$ count its distinct zeros in $[0,2\pi)$ and let $d(g)$ count those at which it changes sign. Littlewood's cosine zero problem asks how small $Z(f_A)$ can be for a given number of terms. For nonnegative frequencies the extremal function is
\[
Z(N)=\min\bigl\{Z(f_A):A\subseteq\Z_{\ge0},\ |A|=N\bigr\}.
\]
There is no restriction on the largest frequency. Littlewood~\cite[Problem~22]{littlewood} posed the question in 1968 for distinct integer frequencies and suggested that the answer might be close to $N-1$. It also appears in Green's collection~\cite[Problem~82]{green}.

The consecutive frequencies $1,\ldots,N$ do give at least $N-1$ zeros. At each nontrivial $N$th root of unity the geometric sum vanishes, and so does its real part. Borwein, Erd\'elyi, Ferguson and Lockhart~\cite{befl} showed that deleting selected frequencies from an interval can leave a sum with only $O(N^{5/6}\log N)$ zeros. They asked whether $Z(N)$ must at least tend to infinity.

Erd\'elyi~\cite{erdelyi16} and Sahasrabudhe~\cite{sahasrabudhe} independently proved that it does. Sahasrabudhe obtained a lower bound of order $(\log\log\log N)^{1/2-o(1)}$, and Erd\'elyi~\cite{erdelyi20} raised the exponent to $1-o(1)$. Bedert~\cite[Theorem~1.3]{bedert} proved a lower bound of order $\log\log N/\log\log\log N$. Our first theorem gives a power of $\log N$ and counts sign changes.

\begin{theorem}\label{thm:lower}
There is an absolute constant $c>0$ such that, for all sufficiently large $N$, every $N$-element set $A\subseteq\Z$ satisfies
\[
d(f_A)\ge c\left(\frac{\log N}{\log\log N}\right)^{1/3}.
\]
\end{theorem}

For the upper bound, Konyagin~\cite{konyagin} constructed examples with $O((N\log N)^{2/3})$ zeros for arbitrarily large $N$. Ju\v{s}kevi\v{c}ius and Sahasrabudhe~\cite[Theorem~1.1]{js} independently obtained the same bound for every $N$ by analyzing random deletions from an interval. Our second theorem removes the logarithmic factor.

\begin{theorem}\label{thm:upper}
There is an absolute constant $C$ such that for every $N\ge1$ there is a set $A$ of $N$ distinct positive integers with $Z(f_A)\le CN^{2/3}$.
\end{theorem}

The lower bound builds on the connection between sign changes and periodic stretches of Fourier coefficients developed in~\cite{sahasrabudhe,erdelyi20,bedert}. When $f_A$ has few sign changes, multiplication by a short integer polynomial leaves few nonzero coefficients. Between the exceptional indices, the coefficients of $2f_A$ are periodic. The mean of a nonzero periodic sequence can be small, even when its entries are integers. Translating a Fej\'er kernel over the grid of a period recovers all the Fourier modes of the sequence, whose absolute values sum to at least one. Only translates centered close to a sign change can have large $L^1$ norm after multiplication by $f_A$, and each sign change accounts for at most one such center.

For the upper bound we start with $1,\ldots,n$ and delete frequencies only among $1,\ldots,m$. Multiplying the sum by $2\sin(x/2)$ turns the contribution from the full interval into $\sin((n+1/2)x)-\sin(x/2)$. At an angle of order $1/L$, deleting a single frequency changes this expression by $O(1/L)$, while deleting a block of $L$ consecutive frequencies can change it by an absolute constant. Choosing whole blocks independently gives a set of possible zeros of length $O(m^{-1/2})$. Balancing $n/\sqrt m$ and $m$ gives the exponent $2/3$. It remains open whether $Z(N)\ge N^\delta$ for some absolute $\delta>0$ and all sufficiently large $N$.

\section{The lower bound}
\label{sec:lower}

Use normalized measure $d\mu=dx/(2\pi)$ on $\T=\mathbb R/(2\pi\Z)$ for Fourier coefficients and norms. Write
\[
F(x)=2f_A(x)=\sum_{j\in\Z}b_j e^{ijx},\qquad X=\log(2N),\qquad D=1+d(f_A).
\]
Since $b_j=\mathbf1_A(j)+\mathbf1_A(-j)$, we have $b_{-j}=b_j\in\{0,1,2\}$ and $\sum_j b_j=2N$. We use the ordered Littlewood inequality of McGehee, Pigno and Smith~\cite{mps}. For integers $n_1<\cdots<n_s$ and complex coefficients $v_k$, it states that
\begin{equation}\label{eq:ordered}
\sum_{k=1}^s\frac{|v_k|}{k}\ll\left\|\sum_{k=1}^s v_k e^{in_kx}\right\|_1.
\end{equation}
Zero coefficients may be included in the list. In particular, if a trigonometric polynomial has integer Fourier coefficients and $J$ of them are nonzero, its $L^1$ norm is at least $c\log(1+J)$. All logarithms are natural. Implied constants are absolute unless a dependence is indicated.

\begin{lemma}\label{lem:multiplier}
Suppose $N$ is sufficiently large and $D\le X$. Put $m=\lceil20D\log X\rceil$. There is a polynomial $Q\in\Z[z]$ of degree at most $m$, with coefficients in $\{-1,0,1\}$, $Q(0)\ne0$ and $Q(1)=0$, such that $Q(e^{ix})F(x)$ has at most $\exp(Cm)$ nonzero Fourier coefficients.
\end{lemma}

\begin{proof}
Consider the $2^{m+1}$ polynomials $R(z)=\sum_{j=0}^m\varepsilon_j z^j$ with $\varepsilon_j\in\{0,1\}$. At each sign change $\xi$ and at $\xi=0$, round the real and imaginary parts of $R(e^{i\xi})$ down to multiples of $1/(2X)$. Each coordinate lies in $[-m-1,m+1]$, so there are at most $(C(m+1)X)^{2D}$ records. For large $N$ this is at most $X^{6D}<2^{m+1}$, since $D\le X$. Subtract two polynomials with the same record and divide out the lowest power of $z$. The resulting $Q$ satisfies $|Q(e^{i\xi})|\le1/X$ at all the recorded points. In particular $Q(1)=0$ by integrality.

Put $q(x)=Q(e^{ix})$ and $w=s|q|$, where $s$ takes the constant sign of $F$ between successive sign changes. For $\Lambda=\supp\widehat F$ we have
\[
\|qF\|_1=\int_{\T}Fw\,d\mu\le2\sum_{k\in\Lambda}|\widehat w(k)|.
\]
The terms with $|k|\le m$ contribute $O(\sqrt m\,\|q\|_2)$ by Cauchy--Schwarz and Parseval. Between sign changes, $w$ is absolutely continuous with derivative $g=s(|q|)'$ almost everywhere. Its jumps have size at most $2/X$. Integrating by parts on the sign intervals therefore gives
\[
|k\widehat w(k)|\le|\widehat g(k)|+CD/X\qquad(k\ne0).
\]
Now $\|g\|_2\le\|q'\|_2\le m\|q\|_2$. By Cauchy--Schwarz, the sum of $|\widehat g(k)|/|k|$ over $|k|>m$ is $O(\sqrt m\,\|q\|_2)$. The jumps contribute $O(D)$ because $\Lambda$ contains at most $2N$ integers and $\sum_{k\in\Lambda\setminus\{0\}}1/|k|\ll X$. As $\|q\|_2\le\sqrt{m+1}$, we obtain $\|qF\|_1\ll m$. The coefficients of $qF$ are integers, so \eqref{eq:ordered} proves the lemma.
\end{proof}

\begin{lemma}\label{lem:modes}
Let $\ell=\deg Q$ and $S=\supp\widehat{qF}$, where $q(x)=Q(e^{ix})$. There is an integer $\ell\le P\le3^\ell$ with the following property. On each interval of at least $P+\ell$ consecutive integers disjoint from $S$, the coefficients $b_j$ agree with a $P$-periodic sequence whose Fourier modes lie in
\[
\Omega=\{2\pi k/P:k=0,\ldots,P-1,\ Q(e^{2\pi i k/P})=0\}.
\]
In particular, $0\in\Omega$ and $|\Omega|\le\ell$.
\end{lemma}

\begin{proof}
The ring $\F_3[z]/(Q)$ has $3^\ell$ elements, and $z$ is a unit since $Q(0)=\pm1$. Two of $1,z,\ldots,z^{3^\ell}$ have the same image in this ring. Cancelling the smaller power gives $1-z^P=RQ$ in $\F_3[z]$ for some $1\le P\le3^\ell$. The degrees give $P\ge\ell$ and $\deg R=P-\ell$.

View $F$ as the Laurent polynomial $\sum_j b_jz^j$. On an interval $I$ disjoint from $S$, all coefficients of $QF$ vanish. If $j-P$ and $j$ belong to $I$, the $j$th coefficient of $R(QF)$ vanishes as well. Thus $b_j-b_{j-P}\equiv0\pmod3$. Both entries lie in $\{0,1,2\}$, so they agree. This gives a $P$-periodic sequence $v$ agreeing with $b$ on $I$.

Write $Q(z)=\sum_{i=0}^\ell q_i z^i$. If $|I|\ge P+\ell$, then $\sum_{i=0}^\ell q_i v_{j-i}=0$ holds over the integers for a full period of indices $j$, hence for every $j$. In the discrete Fourier expansion of $v$, the mode $e^{-ij\theta}$ is multiplied by $Q(e^{i\theta})$ in this recurrence. Only modes in $\Omega$ can occur.
\end{proof}

\begin{lemma}\label{lem:primitive}
Let $G(x)=\sum_j u_j e^{ijx}$ be a nonzero real even trigonometric polynomial with $|u_j|\le2$. If $u_{j+1}\ne u_j$ at $K$ indices, then $\|G\|_1\ll(1+d(G))\log(2+K)$.
\end{lemma}

\begin{proof}
Following Bedert~\cite[Proposition~3.1]{bedert}, consider the primitive $V(x)=\int_0^xG(t)\,dt=u_0x+2\sum_{j\ge1}u_j\sin(jx)/j$. For $0<x\le\pi$, the terms with $j\le1/x$ contribute $O(1)$, and those with $1/x<j\le(K+2)/x$ contribute $O(\log(2+K))$. The remaining indices form at most $K+1$ constant intervals. On one starting at $a>(K+2)/x$, the partial sums of $\sin(jx)$ are $O(1/x)$ by the geometric sum formula, so partial summation bounds its contribution by $O(1/(ax))=O(1/(K+2))$. Hence $\sup_{[0,\pi]}|V|\ll\log(2+K)$. On each sign interval the integral of $|G|$ is the absolute difference of the endpoint values of $V$. Summing and using evenness proves the estimate.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:lower}]
If $D>X$ the conclusion is immediate. Otherwise choose $Q,S,P,\Omega$ as in Lemmas~\ref{lem:multiplier} and~\ref{lem:modes} and put $M=P\lceil X\rceil$. For $\theta\in\Omega$ define
\[
H(x)=\left|\frac1M\sum_{r=0}^{M-1}e^{irx}\right|^2,\qquad U_\theta(x)=F(x)H(x-\theta).
\]
The Fourier coefficients of $H$ are nonnegative, sum to one, and vanish for $|k|\ge M$. The convolution formula $\widehat U_\theta(j)=\sum_k\widehat H(k)e^{-ik\theta}b_{j-k}$ therefore gives $|\widehat U_\theta(j)|\le\widehat U_0(j)\le2$ for every $j$.

Let $E$ be the set of integers within distance $2M$ of $S$. Since $|E|\le(4M+1)|S|$, $|S|\le e^{Cm}$ and $P\le3^m$, we have $\log(2+|E|)\ll m$. For $j\notin E$, the interval of $\Z\setminus S$ containing $j$ includes $[j-2M,j+2M]\cap\Z$. It is long enough for Lemma~\ref{lem:modes}, and every coefficient in the convolution at $j$ lies in this same interval. Write its periodic sequence as $v_k=\sum_{\omega\in\Omega}c_\omega e^{-ik\omega}$, where $c_\omega=P^{-1}\sum_{r=0}^{P-1}v_r e^{ir\omega}$. Since $P$ divides $M$, the kernel $H$ is one at zero and vanishes at every other point of the $P$-point grid. Thus
\begin{equation}\label{eq:recover}
\widehat U_\theta(j)=\sum_{\omega\in\Omega}c_\omega e^{-ij\omega}H(\omega-\theta)=c_\theta e^{-ij\theta}\qquad(j\notin E).
\end{equation}
In particular, $\widehat U_0(j)=c_0$ is the mean of the stretch. It stays constant on each interval outside $E$, so $\widehat U_0$ changes value at most $2|E|$ times. Since $H\ge0$, $U_0$ has the same sign changes as $F$. Lemma~\ref{lem:primitive} gives $\|U_0\|_1\ll Dm$. Applied to $F$ itself, whose coefficients change value at most $4N$ times, it gives $\|F\|_1\ll DX$.

Let $\Gamma\subseteq\Omega$ consist of the centers at circular distance at least $\pi/(2P)$ from every sign change of $F$. The grid spacing is $2\pi/P$, so $|\Omega\setminus\Gamma|\le d(f_A)$. For $\theta\in\Gamma$, $F$ has constant sign on the arc of radius $\pi/(2P)$ about $\theta$. Outside that arc the geometric sum gives $H(x-\theta)\ll(P/M)^2$. Hence
\[
\|U_\theta\|_1\le\left|\int_{\T}U_\theta\,d\mu\right|+O\bigl((P/M)^2\|F\|_1\bigr)\ll1 \qquad(\theta\in\Gamma).
\]
Here the integral is $\widehat U_\theta(0)$, of magnitude at most two, and $DX\le X^2$.

On any nonzero periodic stretch, Fourier inversion gives $\sum_{\theta\in\Omega}|c_\theta|\ge1$ because some entry is a positive integer. Moreover $|c_\theta|\le c_0$ because all entries are nonnegative. It follows from \eqref{eq:recover} that whenever $j\notin E$ and $\widehat U_0(j)>0$,
\[
1\le\sum_{\theta\in\Gamma}|\widehat U_\theta(j)|+D\,\widehat U_0(j).
\]
List the support of $\widehat U_0$ as $n_1<\cdots<n_s$. This list contains the support of every $\widehat U_\theta$. The coefficients $\widehat U_0(n_k)$ are at most two and sum to $U_0(0)=2N$, so $s\ge N$.

Sum the coefficient inequality for $j=n_k\notin E$ with weights $1/k$. The omitted ranks contribute at most $\sum_{k=1}^{|E|}1/k$. Applying \eqref{eq:ordered} on the common list and using $|\Gamma|\le m$, we obtain
\[
X\ll\log(2+|E|)+\sum_{\theta\in\Gamma}\|U_\theta\|_1+D\|U_0\|_1\ll m+D^2m\ll D^3\log X.
\]
Since $X=\log(2N)$ and $D=1+d(f_A)$, this proves the theorem.
\end{proof}

\section{The upper bound}
\label{sec:upper}

Start with $1,\ldots,n$ and delete a set $B\subseteq\{1,\ldots,m\}$, where $1\le m<n$. For $A=\{1,\ldots,n\}\setminus B$, the Dirichlet kernel identity gives
\begin{equation}\label{eq:sine}
2\sin t\,f_A(2t)=\sin((2n+1)t)-h_B(t),\qquad h_B(t)=\left(1+2\sum_{k\in B}\cos(2kt)\right)\sin t.
\end{equation}
On $(0,\pi/2)$ a zero can occur only in $E_B=\{t\in(0,\pi/2):|h_B(t)|\le1\}$. Ju\v{s}kevi\v{c}ius and Sahasrabudhe~\cite[Lemma~3.1]{js} relate the zero count to the length $|E_B|$. Here a direct count gives the leading term for every $m<n$.

\begin{lemma}\label{lem:count}
With the notation above, $Z(f_A)=2(2n+1)|E_B|/\pi+O(m)$.
\end{lemma}

\begin{proof}
Put $T=2n+1$ and $h=h_B$. Cut $(0,\pi/2)$ at the zeros of $1-h^2$ and $h'^2+T^2h^2-T^2$. Both polynomials have degree at most $4m+2$, and neither vanishes at zero since $h(0)=0$ and $h'(0)=1+2|B|<T$. A nonzero trigonometric polynomial of degree $r$ has at most $2r$ distinct zeros in a period, so there are $O(m)$ cut points.

By \eqref{eq:sine}, a zero on a remaining interval $I$ with $|h|<1$ occurs exactly when one of the two functions
\[
Tt-\arcsin h(t),\qquad Tt+\arcsin h(t)-\pi
\]
takes a value in $2\pi\Z$. Each function is strictly monotone on $I$, since a zero of its derivative would give $h'^2=T^2(1-h^2)$. Its range has length $T|I|+O(1)$ because the arcsine term varies by at most $\pi$ between the endpoints. The two functions thus give $T|I|/(2\pi)+O(1)$ solutions each, with no overlap while $|h|<1$. The cut points account for at most $O(m)$ further zeros, including tangencies. Summing over $I$ gives $T|E_B|/\pi+O(m)$ zeros for $0<2t<\pi$. Reflection and the endpoints give the stated count on a full period.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:upper}]
For large $N$, let $M=8^s$ be the largest power of eight at most $N^{2/3}$. Starting at frequency $1$, lay out $8^{s-j}$ consecutive blocks of length $4^j$ for each $j=0,\ldots,s-1$, in order of increasing length. They occupy fewer than $2M$ positions, since their total length is $M\sum_{j=0}^{s-1}2^{-j}$. Independently include each whole block in $B$ with probability $1/2$. A block of length $L$ starting at $a$ changes $h_B(t)$ by
\[
2\sin t\sum_{k=a}^{a+L-1}\cos(2kt)=2\sin(Lt)\cos((2a+L-1)t).
\]
If $r$ weights have magnitude at least $c>0$, the Littlewood--Offord inequality of Erd\H{o}s~\cite{erdos} gives $\mathbb P(|h_B(t)|\le1)\ll_c r^{-1/2}$. Indeed, fix the other choices and reverse each negative choice, making its weight positive up to a translation of the sum. Subsets with sums in an interval of length less than $c$ form an antichain. By Sperner's theorem their proportion is at most $2^{-r}\binom r{\lfloor r/2\rfloor}\ll r^{-1/2}$. An interval of length two is covered by $O_c(1)$ such intervals.

For $L=4^j$ with $1\le j<s$, take $1/(4L)\le t\le1/L$. Then $\sin(Lt)\ge\sin(1/4)$, and the cosine phases of adjacent blocks of length $L$ differ by $v=2Lt\in[1/2,2]$. Pair adjacent blocks. Since $\cos^2 u+\cos^2(u+v)\ge1-|\cos v|$, at least one weight in each pair has magnitude bounded below by an absolute constant. Thus $\mathbb P(t\in E_B)\ll 8^{-(s-j)/2}$. For $1/4\le t<\pi/2$ use the first $M$ singleton blocks. Pair each odd $k\le M/2$ with $2k$. These pairs are disjoint, and $\max(|\cos(2kt)|,|\cos(4kt)|)\ge1/2$ by the double-angle formula. Thus $\mathbb P(t\in E_B)\ll M^{-1/2}$ on this last range.

The uncovered interval near zero has length $4^{-s}$. The interval for scale $j$ has length at most $4^{-j}$, and $4^{-j}8^{-(s-j)/2}=M^{-1/2}2^{-j/2}$. Integrating gives
\[
\mathbb E|E_B|\ll 4^{-s}+M^{-1/2}\sum_{j=0}^{s-1}2^{-j/2}\ll M^{-1/2}.
\]
Choose $B$ attaining this bound and put $n=N+|B|$. For large $N$ we have $2M<n$, so $\{1,\ldots,n\}\setminus B$ has exactly $N$ elements. Since $M\asymp N^{2/3}$ and $n\le N+2M$, Lemma~\ref{lem:count} with $m=2M$ gives $Z(f_A)\ll n/\sqrt M+M\ll N^{2/3}$. Enlarging the constant covers the remaining $N$.
\end{proof}

\end{document}